\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,booktabs,graphicx,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{charcoal}{HTML}{242424}
\definecolor{faint}{HTML}{494949}
\hypersetup{allcolors=charcoal,
  pdftitle={Regular hypohamiltonian and hypotraceable graphs},
  pdfauthor={Mack Grenfell},
  pdfsubject={Preprint v1. Research, writing, code and review by OpenAI Codex under the direction of Mack Grenfell. Earlier reduction by Claude Fable 5.2.},
  pdfkeywords={hypohamiltonian, hypotraceable, regular graph, vertex connectivity}}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}
  {-2.1ex plus -.3ex minus -.2ex}{1.05ex plus .2ex}
  {\normalfont\large\bfseries\color{charcoal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\bfseries}{.}{.47em}{}
\theoremstyle{paper}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\figone}{\hyperlink{block}{Figure~1}}
\newcommand{\figtwo}{\hyperlink{ring}{Figure~2}}
\newcommand{\topic}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\topsection}[1]{\clearpage\section{#1}}
\newcommand{\word}[1]{\begingroup\thinmuskip=7mu\ensuremath{#1}\endgroup}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23.5}{27}\selectfont\bfseries Regular hypohamiltonian and\\
hypotraceable graphs\par}
\vspace{9pt}
{\large Mack Grenfell}\hfill{\small Preprint v1\quad 20 December 2026}\par
\endgroup
\vspace{14pt}
\noindent
A graph is \emph{hypohamiltonian} if it has no spanning cycle but deleting
any one vertex leaves a graph with a spanning cycle. Replacing cycles by
paths gives the definition of \emph{hypotraceable}. All graphs in the two
theorems are finite, simple and undirected.

\begin{theorem}\label{cycle}
For every integer $k\ge4$ there exists a $k$-regular hypohamiltonian graph
of vertex \mbox{connectivity} four at every even order $n\ge32k+8$.
\end{theorem}
\begin{theorem}\label{path}
For every integer $k\ge4$ there exists a bipartite $k$-regular hypotraceable
graph of vertex \mbox{connectivity} four at every even order $n\ge150k+40$.
\end{theorem}
\noindent
In degree four these bounds give examples on 136 and 640 vertices,
respectively. We make no claim of minimality or priority.

Jooken \cite[Theorems 2 and 4]{high} constructs graphs with connectivity
and minimum degree both equal to $k$. Here we prescribe every degree
and keep connectivity four. The obstruction to regularity in
\cite[Proposition 11]{log} concerns a specific block. We use a different
block with four terminals, two at each end.
Whenever two disjoint paths cover the block and have these four endpoints,
they must pair the terminals at each end. Each terminal can use only
one edge in such a cover, however large its degree. This lets us raise
all four degrees at a central piece without changing the pairing rule.

\section{A bipartite piece}\label{piece}
Fix $k\ge4$. For $m\ge k$ take two sets of vertices $A_i,B_i$, indexed
modulo $m$, with signs $+$ and $-$ respectively. Form $J(m)$ from the edges
\[
             A_iB_{i+d}\qquad(-1\le d\le k-2)
\]
by omitting $A_0B_2$ and $A_1B_3$. The $k$ shifts are distinct modulo $m$.
The four \emph{ports} $A_0,A_1,B_2,B_3$ have degree $k-1$, all other
vertices degree $k$. The following paths use only shifts $-1,0,1$.
Compare the linear strip in \cite[\S2.4]{bip}.

For $i\in\{0,1\}$ and $j\in\{2,3\}$ a spanning path from $A_i$ to $B_j$
is given by
\[
 A_i,\ B_1,\ A_{1-i},\ B_0,\quad
 \underbrace{A_{m-1},B_{m-1},\ldots,A_4,B_4}_{\text{decreasing pairs, empty if }m=4},
 \quad A_3,\ B_{5-j},\ A_2,\ B_j.
\]
After deleting $B_s$, list the $A$ vertices in cyclic index order
$1,2,\ldots,m-1,0$. Fill the gaps with the $B$ vertices in that same
order omitting $s$. Before the omission each gap receives the index of
its predecessor, and from the omission onwards that of its successor.
The endpoints are $A_1,A_0$. After deleting $A_s$, exchange $A,B$ and
start the cyclic list at 3, ending at 2. Thus a deletion always permits a
spanning path between the two ports of the opposite sign.

\topsection{A block with four terminals}\label{blocksec}
Use seven disjoint copies of $J(k)$, called $a_i,b_i,c_i$ for $i=0,1$
and $Z$. We call these copies \emph{bags}. Add four vertices, the
\emph{hubs} $x_i$ of sign $+$ and $y_i$ of sign $-$, for $i=0,1$.
An arrow specifies an undirected edge from a positive vertex to a
negative vertex. At a bag assign the two tails to its two positive ports
and the two heads to its two negative ports, in any bijective order.
For each $i=0,1$ add the edges
\begin{align*}
 a_i\to b_i\to c_i\to a_i,\qquad b_i\to a_{1-i},\qquad
 &x_i\to b_i,\quad x_i\to c_i,\quad a_i\to y_i,\quad c_i\to y_i,\\[-2pt]
 &x_i\to Z,\quad Z\to y_i .
\end{align*}
\noindent\hypertarget{block}{}\makebox[\linewidth][c]{\begingroup\setlength{\unitlength}{1bp}%
\begin{picture}(440,208)%
\put(0,0){\includegraphics[width=440bp]{block.pdf}}%
\put(14.00,162.00){\makebox(0,0){$+$}}%
\put(43.00,154.35){\makebox(0,0){\color{white}$x_0$}}%
\put(426.00,162.00){\makebox(0,0){$-$}}%
\put(397.00,154.35){\makebox(0,0){\color{white}$y_0$}}%
\put(14.00,62.00){\makebox(0,0){$-$}}%
\put(43.00,54.35){\makebox(0,0){\color{white}$y_1$}}%
\put(426.00,62.00){\makebox(0,0){$+$}}%
\put(397.00,54.35){\makebox(0,0){\color{white}$x_1$}}%
\put(145.00,155.35){\makebox(0,0){$b_0$}}%
\put(295.00,155.35){\makebox(0,0){$a_0$}}%
\put(220.00,192.35){\makebox(0,0){$c_0$}}%
\put(145.00,53.35){\makebox(0,0){$a_1$}}%
\put(295.00,53.35){\makebox(0,0){$b_1$}}%
\put(220.00,16.35){\makebox(0,0){$c_1$}}%
\put(220.00,104.35){\makebox(0,0){$Z$}}%
\put(23.00,104.00){\makebox(0,0){\small\textit{Left}}}%
\put(417.00,104.00){\makebox(0,0){\small\textit{Right}}}%
\end{picture}%
\endgroup%
}\par
\smallskip
{\small\noindent\textbf{Figure 1.} The filled circles are single vertices.
The open circles are bags. Each heavy arrow represents one edge here
and $k-3$ edges after the degree adjustment. The short lines on the
left and right mark the four future attachments.\par}

\topic{Adjusting the degrees}
In $Z$ choose two edge-disjoint matchings $M_0,M_1$ of size $k-4$
avoiding the four ports. At $k=4$ both are empty. At $k=5$ take the
single edges $A_2B_0$ and $A_3B_1$ of shift 3. For $k\ge6$ take $M_i$
from shift $3+i$. At most four edges of each shift touch ports.
For each $AB\in M_i$, with $A$ positive, replace $AB$ by $Ay_i$ and
$x_iB$. The matchings may share vertices. They use different hubs,
and within one matching all endpoints are distinct, so simplicity holds.
No edge needed in Section~\ref{piece} for a path has been removed.

The resulting block $D$ is balanced bipartite, meaning that its two
colour classes are equally large. It has $14k+4$ vertices. The hubs
have degree $3+(k-4)=k-1$ and all other degrees are $k$.
The terminal pairs, in positive then negative order, are
\[
                  L=(x_0,y_1),\qquad R=(x_1,y_0).
\]
In $J(m)$ itself use $L=(A_0,B_2)$ and $R=(A_1,B_3)$.
We call either $D$ or $J(m)$ a \emph{member}.

\topsection{Spanning paths in the block}\label{routes}
The following conditions are modelled on Jooken's four-terminal
construction \cite[Lemma 3]{bip}. We need the restriction on paired
paths only for $D$.
\begin{lemma}\label{routing}
Each member admits a spanning path between either choice of
opposite-sign terminals on different ends. After deleting any vertex
it admits a spanning path between the two terminals of the other sign.
In $D$, any two vertex-disjoint paths covering the block with the four
terminals as endpoints must pair $x_0$ with $y_1$ and $x_1$ with $y_0$.
\end{lemma}
\begin{proof}
Section~\ref{piece} deals with $J(m)$. For $D$ use the following
routes on \figone, read from left to right. Each bag stands for one path
between its two indicated ports, and the only edges used at $Z$ outside
the bag are original edges.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}ll@{}}
\toprule
Deletion & Order of visits\\
\midrule
None & \word{x_0\, Z\, y_1\, a_1\, c_1\, x_1\, b_1\, a_0\, b_0\, c_0\, y_0}\\
$x_0$ & \word{y_1\, Z\, x_1\, c_1\, a_1\, b_1\, a_0\, b_0\, c_0\, y_0}\\
Positive in $Z$ & \word{y_1\, a_1\, c_1\, b_1\, x_1\, Z\, x_0\, b_0\, c_0\, a_0\, y_0}\\
Positive in $a_0$ & \word{y_1\, a_1\, c_1\, x_1\, b_1\, a_0\, c_0\, b_0\, x_0\, Z\, y_0}\\
Positive in $b_0$ & \word{y_1\, Z\, x_1\, c_1\, a_1\, b_1\, a_0\, b_0\, x_0\, c_0\, y_0}\\
Positive in $c_0$ & \word{y_1\, a_1\, c_1\, x_1\, b_1\, a_0\, b_0\, c_0\, x_0\, Z\, y_0}\\
\bottomrule
\end{tabular}
\end{center}
Each surviving symbol occurs once. At an intact bag one incident
arrow enters and the other leaves. At a bag missing a positive vertex
both enter. Thus every row lifts using the paths of Section~\ref{piece}.

Interchanging subscripts 0 and 1 gives the other intact request and
the remaining positive deletions. For negative deletions, simultaneously
exchange $x_i$ with $y_i$ and $a_i$ with $b_i$ for both $i$, fix $c_i,Z$,
and reverse all arrows. This preserves the incidence list. No symmetry
of the bag interiors or of the chosen matchings is needed.

\medskip\noindent
Now suppose that two paths as in the last assertion exist. Call their
edges selected. At each bag all vertices have selected degree two.
Summing on its two sides cancels the internal edges, so equally many
selected arrows enter and leave. Every nonempty union of bags must
have a selected exit, since neither path has an endpoint in a bag.

For each $i$, at least one selected edge joins $x_i$ or $y_i$ to the
triangle $a_i,b_i,c_i$. Otherwise that triangle of bags has only two
possible exits, the two edges to the other triangle. Balance forces both.
At $a_i$ the arrival from $b_{1-i}$ then forces $a_i\to b_i$ and
excludes $c_i\to a_i$, since the sole available outgoing edge has
multiplicity one. At $b_i$ the arrival from $a_i$ and the exit to
$a_{1-i}$ exclude $b_i\to c_i$. This leaves $c_i$ without a selected exit.

Each hub has selected degree one. Hence at most one edge per index
$i$ can join its hubs to $Z$. Balance and the need for an exit at $Z$
force two such edges in total, one for each index, incident with hubs of
opposite signs. The portion inside $Z$ connects these two hubs, since it
cannot contain a cycle. They form either $L$ or $R$, forcing both pairs.
\end{proof}

\noindent
This argument uses balance as in \cite[\S1]{cubic} and a restriction
on two disjoint paths as in \cite[Lemmas 8--9]{high}. Here a single block
already excludes two paths across it.

\topsection{The cycle construction}\label{cycles}
Take disjoint members $D_0,J_0,D_1,J_1$ as in \figtwo. Use copies
of $D$ for the two blocks. Let $J_0=J(k)$ and $J_1=J(m)$, where
\[
                          m=k+(n-32k-8)/2 .
\]
A \emph{link} joins the right pair of a member to the left pair of the
next by a matching. Match equal signs on the first three links. On
the last, from $J_1$ to $D_0$, match opposite signs. This is the sign
reversal used in \cite[\S\S5--6]{log}. For sign propagation along a chain
after one deletion compare \cite[Lemmas 11--12]{high}.

\medskip
\noindent\hypertarget{ring}{}\makebox[\linewidth][c]{\begingroup\setlength{\unitlength}{1bp}%
\begin{picture}(440,70)%
\put(0,0){\includegraphics[width=440bp]{ring.pdf}}%
\put(55.00,45.00){\makebox(0,0){$D_0$}}%
\put(33.00,55.00){\makebox(0,0){\small$+$}}%
\put(33.00,35.00){\makebox(0,0){\small$-$}}%
\put(77.00,55.00){\makebox(0,0){\small$+$}}%
\put(77.00,35.00){\makebox(0,0){\small$-$}}%
\put(165.00,45.00){\makebox(0,0){$J_0$}}%
\put(143.00,55.00){\makebox(0,0){\small$+$}}%
\put(143.00,35.00){\makebox(0,0){\small$-$}}%
\put(187.00,55.00){\makebox(0,0){\small$+$}}%
\put(187.00,35.00){\makebox(0,0){\small$-$}}%
\put(275.00,45.00){\makebox(0,0){$D_1$}}%
\put(253.00,55.00){\makebox(0,0){\small$+$}}%
\put(253.00,35.00){\makebox(0,0){\small$-$}}%
\put(297.00,55.00){\makebox(0,0){\small$+$}}%
\put(297.00,35.00){\makebox(0,0){\small$-$}}%
\put(385.00,45.00){\makebox(0,0){$J_1$}}%
\put(363.00,55.00){\makebox(0,0){\small$+$}}%
\put(363.00,35.00){\makebox(0,0){\small$-$}}%
\put(407.00,55.00){\makebox(0,0){\small$+$}}%
\put(407.00,35.00){\makebox(0,0){\small$-$}}%
\end{picture}%
\endgroup%
}\par
\smallskip
{\small\noindent\textbf{Figure 2.} Only the return link reverses signs.
Each line between members represents a single edge. The two return
edges cross without meeting.\par}

\medskip
Each terminal gains its one missing edge, so the graph is simple and
$k$-regular. Its order is $2(14k+4)+2k+2m=n$.

\topic{No spanning cycle}
Suppose a spanning cycle exists. At each member sum its selected
degrees on the positive side and subtract the corresponding sum on
the negative side. The result is zero by balance, and all internal
edges cancel.

Write $s_0,s_1,s_2,s_3$ for the four links' signed sums, starting
with the link out of $D_0$. We count selected edges at the departing
member with weight $+1$ or $-1$ according to the terminal sign.
The equations at $J_0,D_1,J_1,D_0$, respectively, are
\[
 s_0+s_1=0,\qquad s_1+s_2=0,\qquad s_2+s_3=0,\qquad -s_3+s_0=0.
\]
Hence all four sums vanish. Each link has one edge of each sign at
departure, so the cycle uses both or neither.

Call $J_0$ and $J_1$ the junctions. A block must use at least one
link. With just one used link it returns the cycle to the same junction. If both links are used, the restriction to the block is a pair
of disjoint paths covering it, since there are four endpoints and no
internal circuit. Lemma~\ref{routing} again returns each passage to
its original junction. The cycle therefore cannot visit both junctions, a contradiction.

\topic{Every one-vertex deletion}
Use exactly one edge of each link. Choose the two ends in the member
with the deletion to have sign opposite the deleted vertex. In each of
the other three members change sign between arrival and departure.
There is one further change on the return link. Since the total number
of changes is even, the choices agree all the way round, including when
a port is deleted. Lemma~\ref{routing} supplies all four paths. Their
concatenation with the selected links is one spanning cycle. This proves
the hypohamiltonicity assertion of Theorem~\ref{cycle}.

\topsection{The path construction}\label{paths}
We realise the terminal conditions of Jooken's $X(S)$
\cite[Lemma 4]{bip} and use his Petersen construction, colouring
argument and two deletion orders \cite[Observation 5 and Theorem 6]{bip}.

\topic{One chain}
Take $X=D,J(m),D$ with a link matching opposite signs at each join.
The exposed ends are the left pair of the first block and the right
pair of the last. The chain is balanced bipartite. It has a spanning
path between either choice of opposite signs on different ends.
After one deletion it has a spanning path between the two exposed
terminals of the opposite sign. Indeed, apply Lemma~\ref{routing}
in order. Each intact member and each link changes sign, while a
member with a deletion uses the same sign at both ends.

When we restrict a path to one member, a used link edge creates an
endpoint at its terminal unless the path itself ends there. No two link
edges share a terminal.

A spanning path between the two terminals at one exposed end would have
to use both edges of the link incident with that block, by parity
and connectivity. Lemma~\ref{routing} would then join those two
terminals within the block, already completing the path.

Nor can two disjoint paths cover $X$ with the four exposed terminals
as endpoints. Each link must be used twice or not at all, by parity.
At either end the exposed pair is joined locally, by Lemma~\ref{routing}
if the adjacent link is used and by isolation otherwise. This accounts
for both paths but misses the nonempty middle bag.

\topic{Five chains}
Index the chains modulo five. Denote the two ends of chain $i$ by
$u_i,v_i$, in that order. For each arrow
\[
                     u_i\longrightarrow u_{i+1},\qquad
                     v_i\longrightarrow v_{i-2}
\]
join the positive terminal of its tail to the negative terminal of its head.
The graph is simple, bipartite and $k$-regular. At $m=k$ throughout,
the order is $5(30k+8)=150k+40$. Increase $m$ in one chain by
$(n-150k-40)/2$.

A spanning path would leave at least three chains containing neither
endpoint. Each such chain uses two attachment edges. Indeed, the number
is positive and even, and four would give the excluded pair of paths.
The spanning path inside the chain uses different ends and, by balance,
opposite signs. Colour each of these ends by whether it uses the incoming
or outgoing edge. The colours of $u_i,v_i$ differ. For an arrow between
coloured ends, its tail chooses outgoing exactly when its head chooses
incoming, so their colours differ too. For indices differing by one the $u$ colours differ directly.
For indices differing by two the $v$ colours differ, so the complementary
$u$ colours differ again. Three pairwise distinct $u$ colours are impossible.

\topic{Deleting a vertex}
Relabel cyclically to put the deletion in chain zero. The chain sizes
need not agree.
Use Jooken's $Q_{\rm in},Q_{\rm out}$ \cite[p.~8]{bip}, with
$p,q,r,s,t$ indexed from 0 to 4. Each pair denotes one chain traversal.
\begin{center}
\begin{tabular}{@{}ll@{}}
Positive deletion & $u_3v_3\quad v_1u_1\quad u_2v_2\quad v_0u_0\quad u_4v_4$\\
Negative deletion & $u_2v_2\quad v_4u_4\quad u_3v_3\quad v_0u_0\quad u_1v_1$
\end{tabular}
\end{center}
Chain zero uses two incoming edges in the first row and two outgoing
edges in the second. The other internal chains use one of each.
At each extreme choose the free terminal on the other end with opposite
sign. This gives a single path through all remaining vertices.

\topsection{Vertex connectivity}\label{conn}
To finish both proofs, we establish the following properties for
each member.
\begin{enumerate}
\setlength{\itemsep}{0pt}
\item[(i)] It stays connected on deleting at most two vertices.
\item[(ii)] After three deletions each component contains a surviving terminal.
\end{enumerate}
\noindent
We first check both properties for each bag, using its four original
ports as terminals, even for the modified centre $Z$.

\topic{Bags}
Keep only shifts $-1,0,1$. Each column $A_i,B_i$ is an edge, and
consecutive columns are joined by a matching. If one column is
emptied, the remaining line has at most one singleton and is connected.
Otherwise a join fails only between two singletons of the same sign.
One failure leaves the cyclic list connected. Two failures require
three consecutive singletons of the same sign, isolating only the middle
vertex. Here $m\ge4$.

In that last case all three deletions had the same sign. If the isolated
vertex stays isolated when the remaining shifts are restored, it must
be a port. Every nonport has internal degree at least four before
deletion, even in $Z$, since at $k=5$ the two removed edges are
disjoint and at $k\ge6$ at most two incident edges were removed.
Both ports of the isolated vertex's sign survive, so the main component
contains at least one port. This proves
(i) and (ii).

\topic{Blocks}
If all three deletions are in one bag, the rest of the block is connected.
Removing $Z$ leaves the two triangles joined to each other and to the hubs.
Removing a triangle bag leaves every hub joined to $Z$ and every
remaining triangle bag adjacent to a hub. By (ii) for the damaged bag,
each of its components has an intact attachment to this remainder.

Otherwise contract each remaining bag, using (i), and discard the extra
edges at $Z$. A deletion within a bag costs at most one original edge
in \figone. A hub deletion removes that hub and \emph{all} its incident
edges as a single operation. We need only consider these two operations.

Each bag has four edge-disjoint paths to distinct hubs, with no internal
hub. For $Z$ use the four spokes. For $a_0,c_0$ use the rows
\[
\begin{array}{c@{\qquad}c@{\qquad}c@{\qquad}c}
a_0y_0 & a_0b_0x_0 & a_0c_0b_0a_1y_1 & a_0b_1x_1\\
c_0x_0 & c_0y_0 & c_0a_0b_1x_1 & c_0b_0a_1y_1 .
\end{array}
\]
The symmetries in Section~\ref{routes} cover the other bags. Each
operation can destroy at most one path in a row, even when two paths
share a bag. This proves (ii). Each surviving hub also has three
edge-disjoint paths to $Z$ with disjoint sets of internal hubs. For
$x_0$ take $x_0 Z$, $x_0 c_0 y_0 Z$ and $x_0 b_0 a_1 y_1 Z$.
The same symmetries apply. Thus after at most two operations every
surviving hub reaches $Z$. Each bag reaches a surviving hub by the
four paths above, proving (i).

\clearpage
\topic{Putting the members together}
Contract the members to a multigraph $F$, retaining all edges between
them. In the cycle construction this gives a doubled four-cycle.
In the path construction it gives two five-cycles with corresponding
vertices joined via a middle vertex, each of the two steps doubled.

Both multigraphs are 4-regular and 4-edge-connected. For the latter
claim only the path construction needs comment. A cut splitting both
five-cycles costs at least four edges. Splitting just one costs at least
two edges there and at least two more on a connection to the intact
cycle. Separating the intact cycles costs at least ten edges, and
cutting off middle vertices alone costs at least four. It follows also
that deleting any one vertex of $F$ leaves it connected. Otherwise two
components would each need at least four edges to that vertex.

Now delete at most three vertices of the actual graph. If each member
remains connected, at most three edges of $F$ are lost because the four
terminals in each member are distinct. If one member separates,
all three deletions were there by (i). The other members form a connected
graph by the preceding paragraph, and every component of the damaged
member attaches to it by (ii). Finally, the four external neighbours
of a junction or middle bag separate it from the rest. This proves
connectivity exactly four and completes both proofs.\hfill$\square$

\section{Verification and provenance}\label{verification}
The proofs above require no computation. The accompanying files
give both quartic graphs and a spanning cycle or path for each deletion.
The verifiers contract the balanced bags and retain the selected counts of
both signs. For order 136 the first checks all $2^{25}$ even subsets of
the 48 edges between the 24 parts.
Of these, 5,129 meet the local conditions and none is connected.
For order 640 a second verifier enumerates the permitted attachments
of each chain containing neither endpoint, then tests all $2^{10}$ choices
of attachment edges. None works for three chains at once. We also
check connectivity directly on each example by finding four internally
disjoint paths from each of four fixed vertices to each of its non-neighbours.

Lean 4.24 checks the route table including its symmetries and proves
the impossibility of a connected selection under the projected cycle
equations and necessary cut conditions. Passing from graphs to those equations, lifting the
paths, the Petersen argument and vertex connectivity are written proofs.

\topic{AI disclosure}
Under Mack Grenfell's direction, OpenAI Codex found the block and
generated the proofs, text, figures and code. An earlier reduction by
Claude Fable 5.2 proposed the four-terminal conditions for regular graphs. Three separate
Codex reviews addressed the proofs and literature. No human verification
of the mathematics or external peer review is claimed.

\end{document}